\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,lmodern}
\usepackage[margin=30mm,top=29mm,bottom=30mm,headheight=14pt]{geometry}
\usepackage[linktocpage,colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Defined fourfold Massey products at odd primes}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newcommand{\kk}{\mathbf F_p}
\newcommand{\PP}{\mathbf P}
\newcommand{\GG}{\mathcal G}
\newcommand{\UU}{\overline U}
\newcommand{\res}{\operatorname{res}}
\newcommand{\stab}{\operatorname{Stab}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\cl}[1]{\langle #1\rangle}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\Z}{\mathbf Z}
\newcommand{\cV}{\mathcal V}

\title[Defined fourfold Massey products at odd primes]{Defined fourfold Massey products at odd primes: nonvanishing and splitting index}
\author{requirebuzz}
\date{28 December 2026. Integrated preprint.}
\begin{document}
\begin{abstract}
For every odd prime \(p\) we exhibit defined fourfold Massey products in
the cohomology of an absolute Galois group that do not contain zero.
The examples over complex constants have transcendence degree \(p-1\).
We prove that their splitting index is exactly \(p\): all values on every
prime-to-\(p\) finite extension remain nonzero on the common kernel,
whereas each degree-\(p\) subextension of the common-kernel field
allows a zero. We also give independent-input examples and study the
associated homogeneous splitting spaces. At \(p=3\), over a rational complex
surface function field, the space has points over the henselizations at all
nontrivial valuations trivial on the constants yet has no zero-cycle of
degree one, and its unramified Brauer group is universally constant.
\end{abstract}
\maketitle
\raggedbottom
\noindent\textbf{Scope and version.}
Part I presents the \href{https://requirebuzz.github.io/results/fourfold-massey-nonvanishing/}{first edition}. Part II gives an independent proof of the index and its consequences. Only the final result on profinite completion is conditional.
\enlargethispage{\baselineskip}
\tableofcontents
\clearpage
\part{Defined products and nonvanishing}
\setcounter{section}{0}
\renewcommand{\thesection}{I.\arabic{section}}
\renewcommand{\theHsection}{I.\arabic{section}}
\section{The assertion}
Fix an odd prime \(p\) and put \(k=\kk\).
For a field \(F\) write \(\GG_F\) for its absolute Galois group and
\(H^i(F)=H^i_{\mathrm{cont}}(\GG_F,k)\) with trivial coefficients.
Fix a primitive \(p\)-th root \(\zeta\) in the ground field and identify
\(\zeta\) with \(1\in k\). Write \((a)\) for the Kummer character of \(a\),
with the convention \(g(\sqrt[p]{a})/\sqrt[p]{a}=\zeta^{(a)(g)}\).

\begin{thm}\label{one-main}
Let \(K\) be a field of characteristic different from \(p\) containing
\(\mu_{p^2}\). Take independent variables \(a,t_2,\ldots,t_{p-1}\) and set
\[
 F=K(a,t_2,\ldots,t_{p-1}),\quad r^p=a,\qquad
 b=N_{F(r)/F}\left(1+r+\sum_{j=2}^{p-1} t_j r^j\right).
\]
Put \(x=(a)\), \(y=(b)\) and \(L=F(\sqrt[p]{a},\sqrt[p]{b})\).
For any nonsquare \(\kappa\in k^\times\), the two products
\begin{equation}\label{one-inputs}
 \cl{x,x,x+y,y},\qquad \cl{x,x+y,x+\kappa y,y}
\end{equation}
are defined. Every value of either product has nonzero restriction
to \(H^2(L)\). In particular neither product contains zero.
\end{thm}

For \(p=3\) take \(F=\mathbf C(a,t)\). The norm is
\[
 b=1+a+t^3a^2-3ta .
\]
Thus the first example has entries \((a),(a),(ab),(b)\) over a rational
surface. For \(p=5\) the second example allows \(\kappa=2\).

Theorem~\ref{one-main} gives a negative answer to the question of
Min\'a\v c and T\^an \cite[Conjecture 1.6]{MT} for length four at odd
primes. This is the implication from existence of a defining system to
existence of one with zero value. Merkurjev and Scavia \cite[Theorem 1.3]{MS}
exhibited tuples with zero adjacent cups and \emph{no} defining system.
They proved the implication itself at \(p=2\) in length four \cite{MS2}.
For length three see \cite{MT3}, and for number fields see \cite{HW}.
Our argument uses the ordinary unitriangular group throughout.
The sufficient test of \cite[Theorem 7.5]{GM} uses a larger group at odd
primes. Our proof excludes a lift to the ordinary unitriangular group itself.

Our obstruction separates intersection numbers by stabilizer after
restricting the middle entries to \(L\). Only values coming from systems
over \(F\) are asserted to stay nonzero. Over \(L\) all four inputs are zero.

\section{Producing defining systems}\label{one-defs}
Let \(U_j=U_j(k)\) be the upper unitriangular group. Set
\(\UU_5=U_5/(1+k E_{15})\). For continuous inhomogeneous cochains use
\(df(g,h)=f(h)-f(gh)+f(g)\) in degree one. A defining system with
first superdiagonal \(a_1,\dots,a_4\) is a continuous homomorphism
\(\GG_F\to\UU_5\) with that first superdiagonal. Indeed matrix multiplication
is equivalent to
\[
 dc_{ij}=-\sum_{i<h<j}c_{ih}\cup c_{hj}
 \quad(i<j,\ (i,j)\ne(1,5)),\qquad c_{i,i+1}=a_i.
\]
We take its value to be the class of \(\sum_{1<h<5}c_{1h}\cup c_{h5}\).
An overall sign has no effect here. Zero occurs among the values precisely
when \emph{some} homomorphism to \(U_5\) has the prescribed first entries.
This is the degree-one form of Dwyer's criterion \cite{Dwyer,MS}.

\begin{lem}\label{one-cyclic}
Suppose \(\mu_p\subset F\), \(\mathrm{char}(F)\ne p\) and
\(\alpha,\beta\in H^1(F)\) with \(\alpha\ne0\) and
\(\alpha\cup\beta=0\). There exist one-cochains \(f,h\) with
\[
 df=-\alpha\cup\beta,\qquad
 dh=-\alpha\cup f-\tbinom{\alpha}{2}\cup\beta.
\]
Here the binomial is evaluated pointwise.
\end{lem}
\begin{proof}
Let \(E\) be the extension cut out by \(\alpha\). By the cyclic algebra
norm criterion, \(\beta\) is a norm from \(E\) modulo \(p\)-th powers.
In Kummer cohomology this says that it is a corestriction. Under Shapiro's
isomorphism the augmentation of the regular permutation module
\(k[C_p]\), acted on through \(\alpha\), induces corestriction.
Consequently a continuous cocycle with values in \(k[C_p]\) has augmentation
\(\beta\) (degree-one coboundaries with trivial coefficients are zero).
Write \(k[C_p]=k[U]/(U^p)\), with a generator acting by \(1+U\).
The expansion of this cocycle modulo \(U^3\) is \(\beta+fU+hU^2\).
The cocycle rule with action \((1+U)^{\alpha(g)}\) gives both identities.
This also works for \(p=3\). Compare the augmentation method in \cite{LLSWW}.
\end{proof}

Let \(x,y\) be independent characters, and use the same letters for
the coordinates on \(Q=k^2\) via the quotient \(\pi=(x,y)\).
Write \(a_i\in Q^*\), with their inflations understood. Use the ordered
basis \(x,y\) for determinants. Define
\begin{align}
 D&=(\det(a_1,a_2),\det(a_2,a_3),\det(a_3,a_4)),\label{one-D}\\
 \theta_{(l,m,n)}&=(m a_1-l a_3,\ n a_2-m a_4)\in (Q^*)^2 .\label{one-theta}
\end{align}
The rank of a pair of forms is the dimension of their span.

\begin{prop}\label{one-defined}
If \(\mathrm{char}(F)\ne p\), \(\mu_{p^2}\subset F\) and \(x\cup y=0\),
then every four-tuple of forms in this plane admits a defining system.
\end{prop}
\begin{proof}
First write \(D=\sum_j v_j\) with \(\rank\theta_{v_j}\le1\).
Indeed \(e_1,e_3\) have this property. If \(D_2\ne0\), the forms \(a_2,a_3\)
are independent. Choose \(l\) so that \(a_1-l a_3\) is independent of \(a_2\).
There is a unique \(n\) for which \(n a_2-a_4\) is a multiple of
\(a_1-l a_3\). Thus \((l,1,n)\) completes a basis of the desired type.
Scalar factors can be absorbed into the vectors. If \(D_2=0\), use only
\(e_1,e_3\).

Choose \(\alpha_j,\beta_j\in Q^*\) with
\(\det(\alpha_j,\beta_j)=1\) such that both components of \(\theta_{v_j}\)
are multiples of \(\alpha_j\). By graded commutativity at odd \(p\), the
inflated cup \(\alpha_j\cup\beta_j\) vanishes. Take \(f_j,h_j\) as in
Lemma~\ref{one-cyclic}. For the second superdiagonal choose
\[
 C=(C_1,C_2,C_3)=\sum_j v_j f_j+\pi^* B,\qquad
 dC_i=-a_i\cup a_{i+1}
\]
with \(B\) a vector of one-cochains on \(Q\). Such a correction exists
because in \(H^2(Q,k)\) the product of two forms is their determinant
times \(x\cup y\). Hence the discrepancies of the differentials are
already coboundaries on \(Q\).

The third superdiagonal requires the two cocycles
\[
 R_i=a_i\cup C_{i+1}+C_i\cup a_{i+2},\qquad i=1,2,
\]
to be exact. Closedness follows from the equations for \(dC_i\).
Work momentarily modulo coboundaries and inflations of \emph{arbitrary}
two-cochains on \(Q\). For a form \(a\) and \(df=-\alpha\cup\beta\)
one has \(f\cup a\equiv-a\cup f\). In fact the pointwise product satisfies
\[
 d(fa)(g,h)=-f(g)a(h)-a(g)f(h)
             -\alpha(g)\beta(h)(a(g)+a(h)).
\]
It follows that \((R_1,R_2)\equiv\sum_j\theta_{v_j}\cup f_j\) componentwise.
Each summand is zero in this quotient by the second identity in
Lemma~\ref{one-cyclic}. Thus \(R_i=dB_i'+\pi^*\omega_i\), and
\(d\omega_i=0\) since \(\pi\) is surjective.

Finally \(H^2(Q,k)\) is spanned by \(x\cup y\) and the two Bocksteins
of \(x,y\), by the cyclic group calculation and K\"unneth. All three
inflate to zero. Indeed \(x,y\) lift to characters modulo \(p^2\) by
Kummer theory and the roots of unity hypothesis. This proves exactness
of both \(R_i\), with the same three middle cochains.
\end{proof}

\section{A projective model for the two characters}\label{one-model}
For now suppose \(K\) is algebraically closed of characteristic different
from \(p\). Let \(Z_i\), indexed by \(i\in\mathbf Z/p\), be homogeneous
coordinates on \(\PP=\PP^{p-1}_K\). On the polynomial ring set
\[
 A Z_i=Z_{i+1},\qquad B Z_i=\zeta^{-i}Z_i,\qquad C Z_i=\zeta Z_i .
\]
Then \(AB=CBA\). The group \(G\) they generate is \(U_3(k)\) via
\(A\mapsto 1+E_{12}\), \(B\mapsto 1+E_{23}\), \(C\mapsto 1+E_{13}\).
The elements \(B^v A^u C^w\) are distinct, with multiplication given by
\[
 (u,v,w)(u',v',w')=(u+u',v+v',w+w'+uv').
\]
On the degree-zero function field \(L=K(\PP)\) the action factors through
the faithful quotient \(Q=G/\cl C\), with coordinates \(x=u,y=v\).
Set \(F=L^Q\).

\begin{lem}\label{one-rational}
The fields \(L/F\) and the two characters just constructed agree with
those of Theorem~\ref{one-main}.
\end{lem}
\begin{proof}
Write \(u_i=Z_{i+1}/Z_i\), so \(\prod_i u_i=1\) and \(L=K(u_i:i\bmod p)\).
Then \(A\) shifts the \(u_i\) and \(B\) multiplies them by \(\zeta^{-1}\).
The field of the ratios \(u_i/u_0\) equals \(L^{\cl B}\), since it contains
\(u_0^p\) and \(B\) has order \(p\). Put
\[
 V_j=\sum_i\zeta^{-ij}u_i,\qquad
 r=V_1/V_0,\qquad t_j=V_j/(V_0r^j)\quad(2\le j<p).
\]
Fourier inversion shows that the field of ratios is
\(K(r,t_2,\ldots,t_{p-1})\). Its transcendence degree is \(p-1\), so these
generators are independent. As \(A V_j=\zeta^j V_j\), the invariants are
\(F=K(a,t_2,\ldots,t_{p-1})\) with \(a=r^p\). Now
\[
 u_i=\frac{V_0}{p}
 \left(1+\zeta^i r+\sum_{j=2}^{p-1} t_j(\zeta^i r)^j\right).
\]
Multiplying gives \(b=(p/V_0)^p\). The roots \(r,p/V_0\) have respective
characters \(x,y\), since \(B V_0=\zeta^{-1}V_0\). They generate \(L/F\).
\end{proof}

We need a specific primitive of \(-x\cup y\) on \(\GG_F\). Set
\[
 J=\sum_i Z_i^p,\qquad T=Z_0^p/J\in L^\times,\qquad \eta^p=T .
\]
The smooth hypersurface \(J=0\) is reduced and has no component \(Z_0=0\).
Thus \(T\) is not a \(p\)-th power. The action extends to \(L(\eta)\) by
\(g\eta=(g Z_0/Z_0)\eta\) for \(g\in G\). The formula respects the defining
equation since \(J\) is invariant, and respects multiplication by cancellation
of the ratios. The element \(C\) acts by \(\zeta\) on \(\eta\), so the action
is faithful. Comparing degrees gives \(\Gal(L(\eta)/F)=G\). Its top-right
entry \(\tau\) as a cochain on \(\GG_F\) satisfies
\begin{equation}\label{one-tau}
 d\tau=-x\cup y,\qquad \tau|_{\GG_L}=(T).
\end{equation}

\section{The restriction of an arbitrary system}\label{one-restrict}
Take any defining system for four forms as in \eqref{one-D}. On \(\GG_L\)
write \(w=(w_1,w_2,w_3)\) and \(z=(z_1,z_2)\) for its second and third
superdiagonals. All five entries are characters since the first entries
are zero on this subgroup. The action of \(q\in Q\) on such characters
is \(qf(h)=f(g^{-1}hg)\), where \(g\) lifts \(q\). Under Kummer theory
this is the given action on \(L^\times/L^{\times p}\).

\begin{lem}\label{one-conj}
For some \(h_i\in H^1(F)\) one has
\begin{equation}\label{one-restrictw}
 w_i=D_i(T)+\res h_i,\qquad
 (q^{-1}-1)z=\theta_w(q)\quad(q\in Q).
\end{equation}
Here \(D_i(T)\) means the scalar \(D_i\) times the class \((T)\).
The \(w_i\) are invariant. The restriction of the value of the system
to \(H^2(L)\) is \(w_1\cup w_3\).
\end{lem}
\begin{proof}
The differential of \(c_{i,i+2}-D_i\tau\) is inflated from
\(-a_i\cup a_{i+1}+D_i x\cup y\), exact on \(Q\). Subtracting a normalized
primitive inflated from \(Q\) gives a character \(h_i\) with the asserted
restriction. For \(h\in\GG_L\), conjugating its matrix by the matrix of \(g\)
leaves the second entries unchanged and adds
\[
 \big(a_1(q)w_2(h)-w_1(h)a_3(q),\
       a_2(q)w_3(h)-w_2(h)a_4(q)\big)
\]
to its third entries. Terms involving higher diagonals of \(g\) have
degree at least four and disappear in \(\UU_5\). Finally only the term
with intermediate index \(3\) survives in the value on \(\GG_L\).
\end{proof}

For a prime divisor \(P\) of \(\PP\), denote valuation modulo \(p\) by
\(v_P\) on Kummer classes. Write \(d_P=v_P(w)\in k^3\) componentwise.
This vector is constant on each \(Q\)-orbit. Application of \(v_P\) to
the second equality of \eqref{one-restrictw} yields
\begin{equation}\label{one-support}
 \theta_{d_P}|_{\stab_Q(P)}=0 .
\end{equation}
In particular, if \(v\mapsto\theta_v\) is injective, then \(d_P=0\) at
\emph{every} \(Q\)-stable prime divisor. The stabilizer here is setwise.
There is no assumption about commutativity of the image of \(\GG_L\)
in a putative lift to \(U_5\).

\section{Weights and the intersection congruence}\label{one-intersection}
All cycles in this section are on \(\PP\), with its action from
Section~\ref{one-model}. We keep integer multiplicities until explicitly
reducing modulo \(p\).

\begin{lem}\label{one-degree}
Every \(Q\)-stable integral subvariety of \(\PP\) of codimension one or
two has degree divisible by \(p\).
\end{lem}
\begin{proof}
Let \(R\) be its homogeneous coordinate ring. Each graded piece \(R_m\)
is a \(G\)-module with \(C\) acting by \(\zeta^m\). If \(p\nmid m\), the
operator \(B\) cycles the eigenspaces of \(A\) transitively among the
\(p\) possible eigenvalues, so \(p\mid\dim_K R_m\). Let \(P_R\) be its
Hilbert polynomial of degree \(d\le p-2\). Then \(d!P_R\) has integer
coefficients, as follows by expanding the eventually integer-valued
polynomial in the shifted binomial basis. Its reduction vanishes at all
\(p-1\) nonzero residues by taking large \(m\) in each residue class.
It is therefore zero. Its leading coefficient is the degree in question.
\end{proof}

For \(X\in (L^\times/L^{\times p})^Q\) denote by \(r_P\in[0,p-1]\)
the integral lift of \(v_P(X)\). Set
\begin{equation}\label{one-weight}
 M_X=\frac1p\sum_P r_P\deg P\in\mathbf Z,\qquad
 \wt(X)=M_X\bmod p\in k .
\end{equation}
Each orbit has total degree divisible by \(p\), by Lemma~\ref{one-degree}
for a singleton and by orbit size otherwise. This proves integrality.
Changing to any finitely supported, orbit-constant system of integral
lifts preserves \(\wt(X)\), since the changes are multiples of \(p\) on
each orbit. In particular \(\wt\) is additive. For a class from \(F^\times\)
use its actual principal divisor, of degree zero. For \((T)\) use the
negative of the hypersurface \(J=0\), since \(p[Z_0=0]\) disappears
modulo \(p\). We conclude
\begin{equation}\label{one-total}
 \wt(\res h)=0,\qquad \wt((T))=-1,\qquad
 \wt(w)=-D
\end{equation}
with the last equality taken coordinatewise.

For a line \(H\le Q\), choose a set \(\mathcal P_H\) of representatives of
the orbits of prime divisors with stabilizer exactly \(H\), and put
\[
 d_H(X)=\sum_{P\in\mathcal P_H}v_P(X)\deg P\ \in k .
\]
Only the finite support of the valuations enters this sum.
If the valuations vanish on \(Q\)-stable primes then
\(\sum_H d_H(X)=\wt(X)\), as the free orbits have size \(p^2\).
Combining \eqref{one-support} and \eqref{one-total}, when \(\theta\) is injective
we obtain vectors \(d_H=d_H(w)\) satisfying
\begin{equation}\label{one-directions}
 \sum_H d_H=-D,\qquad \theta_{d_H}|_H=0 .
\end{equation}
The next lemma separates the stabilizers in a cup product relation.

\begin{lem}\label{one-key}
Let \(X,Y\in (L^\times/L^{\times p})^Q\) have zero valuations modulo \(p\)
at every \(Q\)-stable prime divisor. If \(X\cup Y=0\) in \(H^2(L)\), then
for every line \(H\le Q\),
\begin{equation}\label{one-perH}
 \wt(X)d_H(Y)-\wt(Y)d_H(X)=0 .
\end{equation}
\end{lem}
\begin{proof}
Use the standard lifts \(r_P,s_P\) of the valuations of \(X,Y\),
respectively. Let \(S\) be their combined support. For each \(P\in S\)
choose a homogeneous equation \(F_P\), and choose a linear form \(\ell\)
whose hyperplane is outside \(S\). Representatives of \(X,Y\) are
\[
 f=\frac{\prod_{P\in S}F_P^{r_P}}{\ell^{pM_X}},\qquad
 g=\frac{\prod_{P\in S}F_P^{s_P}}{\ell^{pM_Y}} .
\]
Indeed the quotients by any original representatives have divisors
divisible by \(p\). Since \(\operatorname{Pic}(\PP)=\mathbf Z\) and \(K\)
is algebraically closed, such quotients are \(p\)-th powers.

\smallskip
\noindent\emph{Integrality at each prime.}
Define a codimension-two cycle for \(P\in S\) by
\begin{equation}\label{one-cycles}
 \Gamma_P=\frac1p\sum_{R\in S\setminus\{P\}}
 (s_P r_R-r_P s_R)\,[P]\cdot[R] ,
\end{equation}
using proper intersections of distinct hypersurfaces as actual cycles.
Set \(\Gamma_P=0\) off \(S\). We claim that \(\Gamma_P\) has integral
coefficients. The tame residue of the cup at \(P\) gives
\[
 \left.f^{s_P}/g^{r_P}\right|_P\in K(P)^{\times p}.
\]
The factor at \(P\) cancels before restriction, and the possible sign
is a \(p\)-th power. We may choose the auxiliary hyperplane not to
contain any of the finitely many codimension-two components in the
pairwise intersections of the support divisors; the calculation of
integrality is independent of this choice. This is the usual residue formula for a Kummer symbol,
or follows by writing the two functions as uniformizer powers times units,
using the unit residue formula and graded commutativity.

Take the divisor of the restricted function on the normalization of \(P\)
and push it forward. This gives the numerator of \eqref{one-cycles} plus
\(
 p(r_P M_Y-s_P M_X)[P]\cdot[\ell=0].
\)
In particular the numerator is divisible by \(p\) coefficient by coefficient.
For clarity, at a codimension-one point of \(P\) the local ring \(A_0\)
is a one-dimensional local domain. Its finite normalization \(B_0\)
has \(B_0/A_0\) of finite length. Multiplication by a nonzero local equation
on this quotient has kernel and cokernel of equal length. Consequently
the length of \(A_0\) modulo that equation equals the corresponding length
on \(B_0\) as an \(A_0\)-module. The latter is the sum of the branch
orders with residue degrees. This proves the pushforward formula also
at singular points, using a local trivialization of the homogeneous forms.

\smallskip
\noindent\emph{Cancellation for a fixed stabilizer.}
The cycles obey
\begin{equation}\label{one-cyclesum}
 \Gamma_{qP}=q\Gamma_P,\quad \sum_P\Gamma_P=0,\quad
 \deg\Gamma_P=(s_P M_X-r_P M_Y)\deg P .
\end{equation}
These identities follow from invariance of the multiplicities, symmetry
of the intersection cycles, and B\'ezout's degree formula, respectively.
The auxiliary hyperplane no longer occurs.

Fix \(H\). We show that \(\sum_{P\in\mathcal P_H}\deg\Gamma_P\) is
divisible by \(p\), grouping the codimension-two components \(W\) by
\(Q\)-orbit. If \(\stab_Q(W)\) does not contain \(H\), its orbit under
\(H\) has size \(p\). Each cycle in the sum is \(H\)-invariant, so the
contribution is divisible by \(p\). If \(W\) is \(Q\)-stable, apply
Lemma~\ref{one-degree} to \(\deg W\).

It remains to treat an orbit with stabilizer exactly \(H\). Write
\([W]\Gamma\) for the integer coefficient of \(W\) in \(\Gamma\).
For a representative \(W\) of this orbit, the total multiplicity before
multiplying by \(\deg W\) is
\begin{align*}
 \sum_{P\in\mathcal P_H}\ \sum_{q\in Q/H} [qW]\Gamma_P
 &=\sum_{P\in\mathcal P_H}\ \sum_{q\in Q/H}[W]\Gamma_{q^{-1}P}\\
 &=\sum_{\stab_Q(P)=H}[W]\Gamma_P\\
 &=-\sum_{\stab_Q(P)\ne H}[W]\Gamma_P .
\end{align*}
In the last sum \(Q\)-stable primes have zero cycle by hypothesis.
All other primes there occur in free \(H\)-orbits with constant coefficient
at \(W\), since \(H\) fixes \(W\). The sum is divisible by \(p\).
Now the degree identity of \eqref{one-cyclesum} gives \eqref{one-perH}.
\end{proof}

\section{Nonvanishing}\label{one-nonvanish}
\begin{proof}[Proof of Theorem~\ref{one-main}]
By Lemma~\ref{one-rational}, \(x,y\) are independent over algebraically
closed constants, hence also over the given constants. The norm equation
implies \(x\cup y=0\) over \(F\), so Proposition~\ref{one-defined} gives
defining systems. To rule out a system with value zero on \(\GG_L\)
we may extend the constants to an algebraic closure of \(K\). Indeed
such a system and its restricted vanishing would persist by pullback.
We now use the model of Section~\ref{one-model}.

For the first tuple the data \eqref{one-D}--\eqref{one-theta} are
\[
 D=(0,1,1),\qquad
 \theta_{(l,m,n)}=((m-l)x-l y,\ n x-m y).
\]
In particular \(\theta\) is injective. Suppose that a defining system
has value restricting to zero. By Lemma~\ref{one-conj}, \(w_1\cup w_3=0\).
The hypotheses on fixed primes in Lemma~\ref{one-key} hold by
\eqref{one-support}. As \(\wt(w_1)=0\) and \(\wt(w_3)=-1\), the lemma gives
\((d_H)_1=0\) for every \(H\). Write \(d_H=(0,m,n)\). The forms
\(m x,n x-m y\) must have a common nonzero kernel by \eqref{one-directions}.
Their determinant is \(-m^2\). Thus every \(m\) is zero, contradicting
\(\sum_H(d_H)_2=-1\).

For the second tuple we have
\[
 D=(1,\kappa-1,1),\qquad
 \theta_{(l,m,n)}=((m-l)x-\kappa l y,\ n x+(n-m)y).
\]
Again \(\theta\) is injective. Now the two weights are both \(-1\).
The same lemma forces \(d_H=(l,m,l)\). The determinant equation is
\[
 (m-l)^2=\kappa l^2 .
\]
Since \(\kappa\) is a nonsquare, all these vectors vanish, contradicting
\eqref{one-directions}. Both arguments apply to every defining system.
\end{proof}

\section{A boundary for the two-character obstruction}
Keep the fields and the characters of Theorem~\ref{one-main} and write
\[
 (a_1,a_2,a_3,a_4)=(x,u x+v y,s x+t y,y)
\]
with both middle entries nonzero. Assume \((u,t)\ne(0,0)\) and
\((v,s)\ne(0,0)\). The first condition makes \(\theta\) injective:
from \((m-sl)x-tl y=0\) and \(un x+(vn-m)y=0\), either \(t\ne0\)
or \(u\ne0\) forces \(m=0\) and then \(l=n=0\).
Here \(D=(v,ut-vs,s)\). A value restricting to zero would force
\(d_H=(\lambda v,m,\lambda s)\) by \eqref{one-perH}. Its two forms have
determinant zero, or equivalently
\begin{equation}\label{one-discr}
 (m-\lambda vs)^2=\lambda^2 uvst.
\end{equation}
For nonsquare \(uvst\) this is impossible in view of the sum in
\eqref{one-directions}. If \(uvst=0\), then \(m=\lambda vs\) and summing
requires \(ut=2vs\), since \(\sum_H\lambda=-1\). Since \(p\) is odd and \(ut\cdot vs=0\), this
requires \(ut=vs=0\). In this exceptional case
\(D=(v,0,s)\) itself has \(\rank\theta_D\le1\), as one of \(v,s\)
is zero.

\begin{cor}\label{one-boundary}
Under these two pair exclusions, if \(uvst\) is a nonsquare or
exactly one of \(ut,vs\) is zero, all the values restrict nontrivially.
If \(p\ge5\) and either \(uvst\) is a nonzero square or \(ut=vs=0\),
the product contains zero. In the latter case vanishing
holds over any field as in Proposition~\ref{one-defined} for any independent
\(x,y\) with zero cup.
\end{cor}

\begin{proof}
Only the last assertion remains. We include the construction to locate
the boundary of the intersection obstruction. Identify \(k^3\) with the
second superdiagonal in the strictly upper triangular Lie algebra of size
five. Write \(M(q)\) for the matrix supported on the first superdiagonal
with entries \(a_i(q)\). Thus
\[
 [M(q),M(q')]=\det(q,q')D,\qquad [M(q),w]=\theta_w(q).
\]
The plane \(W=\{(\lambda v,m,\lambda s)\}\) is abelian under the bracket,
since the corner of the bracket of two such vectors is \(ln'-nl'=0\).
It contains \(D\). For a nonzero square, equation \eqref{one-discr} gives
two distinct lines spanning \(W\). For \(ut=vs=0\), use \(D\) itself.
In either case write \(D=\sum_j v_j\) with \(v_j\in W\) and
\(\rank\theta_{v_j}\le1\). Omit zero summands.

Choose \(\alpha_j,\beta_j\) as in the proof of Proposition~\ref{one-defined}
and \(q_j\) with \(\alpha_j(q_j)=1\). Put \(T_j=\operatorname{ad}M(q_j)\).
On the sum of \(W\) and the third and fourth diagonals the operators
\(\operatorname{ad}M(q)\) commute, since their commutator is a multiple of
\(\operatorname{ad}D\), zero there. Consequently
\[
 [M(q),T_j^i v_j]=\alpha_j(q) T_j^{i+1}v_j\qquad(0\le i\le2).
\]

For each \(j\) take a Lie algebra with basis \(A_j,B_{j,1},\ldots,B_{j,4}\)
and only brackets \([A_j,B_{j,i}]=B_{j,i+1}\) for \(1\le i<4\), together
with their skew counterparts. Its exponential group is a semidirect
product of the four-dimensional additive column by \(k\), with \(1\)
acting by \(\exp(\operatorname{ad} A_j)\) on the column. All groups here
have class at most four, so the truncated Baker--Campbell--Hausdorff
formula and exponentials apply for \(p\ge5\). Concretely the algebra
is realized by a nilpotent Jordan block of size four acting on a last
column in matrices of size five.

There is a homomorphism from \(\GG_F\) into this group with abelianized
coordinates \((\alpha_j,\beta_j)\). Indeed the regular-module cocycle
in Lemma~\ref{one-cyclic} maps to a column cocycle by sending the module
generator to \(B_{j,1}\), with cyclic action as above. The first column
coordinate is its augmentation. Pair this cocycle with \(\alpha_j\).

In the product of the auxiliary Lie algebras take the subalgebra in which
the degree-one coordinates are \((\alpha_j(q),\beta_j(q))_j\) for a
common \(q\in Q\). Map the degree-one part to \(M(q)\), and
\(B_{j,2+i}\) to \(T_j^i v_j\) for \(0\le i\le2\). Brackets of degree-one
elements are preserved by \(\det(\alpha_j,\beta_j)=1\) and \(\sum_j v_j=D\).
The preceding action formula and commutativity of the higher images
check all other brackets. Exponentiation gives a group map to \(U_5\).
The homomorphisms just constructed land jointly in the exponential of
this subalgebra by their degree-one coordinates. Composition proves the
assertion.
\end{proof}

\section{Varying the defining system}\label{one-vary}
We give the variation argument first over a general \(F\) as in
Proposition~\ref{one-defined}. Fix a global system \(\rho_0\) and let
\(M\) be the kernel of the first superdiagonal in \(\UU_5\).
It is additive with coordinates \((h,z)\in k^3\oplus k^2\), and
the conjugation action via \(\rho_0\) is
\[
 q(h,z)=(h,z+\theta_h(q)), \qquad q\in Q .
\]
Differences \(\rho\rho_0^{-1}\) of systems are exactly \(M\)-valued
one-cocycles for this action. A vector \(h\) of three characters occurs
as their first component precisely when
\begin{equation}\label{one-cupcondition}
 \sum_{i=1}^3\theta_{e_i}\cup h_i=0\quad\text{in }H^2(F)^2 .
\end{equation}
Indeed the negative of the indicated cocycle is the required differential
of \(z\). Such a change replaces \(w\) on \(\GG_L\) by \(w+\res h\),
where \(L\) is cut out by \(x,y\). The same description works locally.

\begin{prop}\label{one-infinite}
For either tuple in Theorem~\ref{one-main}, over algebraically closed constants,
the set of values restricted to \(H^2(L)\) contains an infinite linearly
independent sequence.
\end{prop}
\begin{proof}
Work in the projective model. Every restricted value has a nonzero
residue at some prime divisor of \(\PP\). Indeed the proof of
Lemma~\ref{one-key} only used vanishing of all these residues, which would
give the contradiction of Section~\ref{one-nonvanish}. Each value is a symbol
with only finitely many nonzero residues.

Given any finite set of primes, we can change the system so that
\(v_P(w)=0\) on this set. Include complete \(Q\)-orbits. For a representative
\(P\) with stabilizer \(H\), the case \(H=Q\) follows from \eqref{one-support}
and injectivity of \(\theta\). For a line \(H\) take \(b=-d_P\) and
a nonzero \(\alpha\in Q^*\) annihilating \(H\). By \eqref{one-support} both
forms in \(\theta_b\) are multiples of \(\alpha\). For \(H=0\), express
\(-d_P\) as a sum of such vectors \(b\), each with its own \(\alpha\),
using the basis from Proposition~\ref{one-defined}. In each case
\(H\subseteq\ker\alpha\).

Let \(v\) be the place of \(F\) below \(P\). Its decomposition group in
\(L/F\) at \(P\) is \(H\). Its inertia is trivial. In fact each nonidentity
element of \(Q\) has only finitely many geometric fixed points on \(\PP\):
a nontrivial diagonal power of \(B\) has distinct eigenvalues, and a lift
involving a nontrivial shift is a weighted cycle of length \(p\) with
separable characteristic polynomial \(X^p-c\), \(c\ne0\). An inertia
element would fix the divisor pointwise, impossible since \(p-2>0\).

The place \(v\) splits completely in \(E=L^{\ker\alpha}\). By weak
approximation choose an element of \(E^\times\) with valuation one at
one place above \(v\), zero at the others above \(v\), and zero above the
other specified places of \(F\). The class \(\gamma\) of its norm to \(F\)
has valuation one upstairs at \(P\), since the ramification index is one,
and zero on the other specified orbits. Moreover \(\alpha\cup\gamma=0\).
Consequently \(b\gamma\) satisfies \eqref{one-cupcondition}. Summing the
corrections achieves the desired change at all chosen primes.

After choosing finitely many values, apply this construction at all
primes supporting their nonzero residues upstairs. The next restricted
value has zero residue there and a nonzero residue at a new prime,
where all earlier values have zero residue. This proves independence
by induction.
\end{proof}

\section{Finite sets of places on a complex surface}\label{one-approx}
We record a stronger phenomenon at \(p=3\). A divisorial place of a
complex surface function field is a discrete valuation from a prime
divisor on a normal model over \(\mathbf C\). Write \(F_v\) for the
completion and fix compatible separable closures for restriction.
First we prove a finite approximation statement for any odd \(p\).

\begin{prop}\label{one-approxprop}
Let \(F\) be the function field of an integral surface over \(\mathbf C\),
and let \(x,y\in H^1(F)\) be independent with \(x\cup y=0\). Fix
four forms in this plane with \(a_2,a_3\) independent and the linear map
\(b\mapsto\theta_b\) injective. At each divisorial place the tuple admits
a lift to \(U_5\). For any finite set of such places, any prescribed local
defining systems for the tuple are the restrictions of one global
defining system.
\end{prop}
\begin{proof}
Let \(v\) be such a place, with residue field \(k_v\). By Tsen's theorem
and Kummer theory \(H^2(k_v)=0\) \cite[Section 59.67]{Stacks}. We call a
local Kummer character unramified if its valuation modulo \(p\) is zero.
These are exactly the characters inflated from \(k_v\), by Hensel's
lemma. If \(x,y\) are both unramified, all four entries lift over the
residue field by solving the successive superdiagonal equations, since
their obstructions lie in \(H^2(k_v)\). Inflate to \(F_v\).

If some member \(\chi\) of the local span is ramified, the kernel of
\(\chi\cup-:H^1(F_v)\to H^2(F_v)\) is \(k\chi\). Indeed, subtract a
multiple of \(\chi\) from any element of the kernel to make it unramified.
The tame residue of its cup with \(\chi\) then forces its residue class
to vanish, and Hensel's lemma finishes the claim. Thus the tuple is
\((c_i\chi)_i\) locally. Lift \(\chi\) to a character modulo \(p^2\).
Send \(1\) in this cyclic group to the unitriangular matrix supported
above the diagonal only in positions \((i,i+1)\) with entries \(c_i\).
This works since \((1+N)^{p^2}=1\) for \(N^5=0\).

For approximation fix a global system and use the difference cocycles
of Section~\ref{one-vary}. We first need to realize the three characters
\(h\) of each prescribed local difference.

We claim that each local \(h\) satisfying \eqref{one-cupcondition} is a sum
of terms \(b\gamma\), with \(b\in k^3,\ \gamma\in H^1(F_v)\), for which
there is a nonzero \(\alpha\in Q^*\) such that both forms of \(\theta_b\)
are multiples of \(\alpha\) and \(\alpha|_v\cup\gamma=0\).
Fix a basis of vectors \(b\) of rank at most one under \(\theta\), as
constructed in Proposition~\ref{one-defined} using \(\det(a_2,a_3)\ne0\).

If both \(x,y\) are unramified locally, write \(h=b_0(\pi_v)+h^0\)
for a uniformizer \(\pi_v\) and unramified \(h^0\). The residues in
\eqref{one-cupcondition} imply \(\theta_{b_0}|_v=0\).
If the image of \(\GG_{F_v}\) in \(Q\) is a line, both forms for \(b_0\)
are multiples of its annihilator. If the image is all of \(Q\), then
\(b_0=0\) by injectivity of \(\theta\). If the image is
zero, expand \(b_0\) in the fixed basis. The unramified part \(h^0\)
can always be expanded in that basis since pairs of unramified
characters have zero cup.

If \((x,y)|_v=q_0\chi\) with \(\chi\) ramified, write
\(h=b_1\chi+h^0\) with \(h^0\) unramified. The first part expands in the
fixed basis, since every local form is proportional to \(\chi\). Equation
\eqref{one-cupcondition} and the kernel computation above imply that \(h^0\)
belongs to \(\ker(b\mapsto\theta_b(q_0))\otimes_k H^1_{\rm nr}(F_v)\).
Use a basis of that kernel and take \(\alpha\) annihilating \(q_0\).
This proves the claim.

For each term at a chosen place \(v\), let \(E/F\) be cut out by the
global character \(\alpha\). The desired local class \(\gamma\) is a norm
from \(E\otimes_F F_v\), by the cyclic norm criterion, also when split.
Choose norm preimages there and use \(1\) above all other specified
places. Weak approximation in \(E\) realizes their Kummer classes
simultaneously, since local \(p\)-th powers form an open subgroup.
The global norm gives a character agreeing with \(\gamma\) at \(v\)
and zero at the other specified places. Multiplied by \(b\) it satisfies
\eqref{one-cupcondition} globally. Sum these terms and lift the resulting
\(h\) to a global \(M\)-cocycle. At the specified places the remaining
differences are pairs of characters in the trivial submodule \(k^2\).
A final application of weak approximation in \(F\) realizes them exactly.
Here equality of classes gives equality of characters because degree-one
coboundaries with trivial coefficients vanish.
\end{proof}

\begin{cor}\label{one-locglob}
For either tuple of Theorem~\ref{one-main} with \(p=3\) and \(K=\mathbf C\),
let \(\mathcal V\subset H^2(F)\) be its set of values. Then
\[
 0\notin\mathcal V,\qquad
 \mathcal V\cap\ker\!\left(H^2(F)\longrightarrow
                 \prod_{v\in S}H^2(F_v)\right)\ne\varnothing
\]
for every finite set \(S\) of divisorial places. 
\end{cor}
\begin{proof}
Both tuples meet the assumptions of Proposition~\ref{one-approxprop} by
Section~\ref{one-nonvanish}. Prescribe at the chosen places the systems
obtained from local \(U_5\)-lifts. Their simultaneous realization gives
the assertion, while Theorem~\ref{one-main} rules out a global zero.
Conversely for each fixed global system, a nonzero residue of its value
upstairs, as in Proposition~\ref{one-infinite}, gives a divisorial place
downstairs where the value stays nonzero. Indeed the map
\(\PP^2\to\PP^2/Q\) is finite and vanishing after completion downstairs
would imply vanishing after completion upstairs.
\end{proof}

\section{Independent inputs and the regular representation}\label{one-generic}
Here take \(K=\mathbf C\). To obtain independent inputs we change the field.

\begin{lem}\label{one-transfer}
Let \(\Delta\) be a finite group acting faithfully and linearly on a
complex vector space, with \(S\) its rational function field and
\(B=S^\Delta\). Let \(\lambda:\Delta\to k^4\) be a homomorphism.
Suppose the composite \(\GG_B\to\Delta\to k^4\) lifts through the
first superdiagonal \(U_5\to k^4\). Then for any field \(F\) containing
\(\mathbf C\) and any continuous \(\rho:\GG_F\to\Delta\), the tuple
\(\lambda\rho\) admits such a lift.
\end{lem}
\begin{proof}
Let \(E/F\) be the finite Galois extension cut out by \(\rho\), and
\(I=\Gal(E/F)\subseteq\Delta\). On \(E(V)\), the function field of the
same vector space over \(E\), act by \(I\) on the coefficients and by
its given action on the variables. Semilinear descent supplies a basis of
invariant linear forms \(z_1,\ldots,z_d\) over \(E\). Thus
\[
 B\subset E(V)^I=F(z_1,\ldots,z_d)=F',\qquad E(V)=EF'.
\]
For example, the descent assertion follows by taking the \(E\)-span
of the invariant sums \(\sum_{\sigma\in I}\sigma(c v)\) for \(c\in E\)
and linear forms \(v\). A linear functional vanishing on these sums
vanishes on every \(v\), by independence of the field automorphisms.

Restriction of the action on \(EF'\) to \(S\) is the given inclusion
\(I\subseteq\Delta\). Therefore the tuple pulled back from \(B\) to \(F'\)
equals \(\lambda\rho\) pulled back from \(F\), with compatible choices
of embeddings. Any conjugation ambiguity disappears in \(k^4\).
By hypothesis it lifts over \(F'\).

For completeness, a lift over \(F'\) descends here by specialization.
Take the finite \'etale \(U_5\)-torsor associated with it, together with
an isomorphism of its induced \(k^4\)-torsor with the base change of the torsor defined by \(\lambda\rho\). All these finite data spread out
over some nonempty open of \(\mathbf A_F^d\), by clearing denominators
and shrinking so that the algebra is \'etale and the torsor identities
and isomorphisms hold. Since \(F\) is infinite, a rational point in this
open gives the required torsor over \(F\). Its character tuple is unchanged.
\end{proof}

\begin{cor}
For every odd \(p\), there are four linearly independent characters of
an absolute Galois group over a finitely generated extension of
\(\mathbf C\) whose fourfold product is defined and does not contain zero.
\end{cor}
\begin{proof}
Use the regular representation of \(\Delta=\UU_5\) and the first
superdiagonal map \(\lambda\). Over \(B\) the quotient onto \(\Delta\)
gives a defining system, and surjectivity onto \(k^4\) gives independence.
A lift of the tuple would give a lift in Theorem~\ref{one-main} by taking
\(\rho\) to be one of its defining systems in Lemma~\ref{one-transfer}.
\end{proof}

\begin{cor}\label{one-regular}
Let \(S\) be the function field of the complex regular representation
of \(U_3(k)\) and \(B=S^{U_3(k)}\). For the two natural characters on
\(\GG_B\) both products in \eqref{one-inputs} are defined and do not contain zero.
\end{cor}
\begin{proof}
The \(13\)-entry of the quotient map to \(U_3(k)\) makes the cup of the
two characters zero. Apply Proposition~\ref{one-defined}. For nonvanishing use
Lemma~\ref{one-transfer} with the corresponding four linear forms and the
\(U_3(k)\)-extension of \eqref{one-tau}.
\end{proof}
\clearpage
\part{The splitting index and splitting spaces}
\setcounter{section}{0}
\renewcommand{\thesection}{II.\arabic{section}}
\renewcommand{\theHsection}{II.\arabic{section}}
\section{The index problem}
Write \(k=\kk\) for an odd prime \(p\), \(\GG_F\) for an absolute Galois
group and \(H^i(F)=H^i_{\rm cont}(\GG_F,k)\). For a four-tuple of
characters \(\alpha\), let \(\cV_F(\alpha)\) denote the set of values of
its fourfold Massey product. Define
\[
 \ind_F(\alpha)=\gcd\{[E:F]\mid E/F\text{ finite},\
                               0\in\cV_E(\alpha_E)\}.
\]
We identify \(\mu_p\) with \(k\) by a fixed primitive root \(\zeta\), and
write \((a)\) for the character of a \(p\)-th root of \(a\).

\begin{thm}\label{two-main}
Let \(K\) have characteristic different from \(p\) and contain
\(\mu_{p^2}\). In independent variables set
\[
 F=K(a,t_2,\ldots,t_{p-1}),\qquad r^p=a,\qquad
 b=N_{F(r)/F}\left(1+r+\sum_{j=2}^{p-1}t_jr^j\right).
\]
Put \(x=(a),\ y=(b),\ L=F(\sqrt[p]{a},\sqrt[p]{b})\).
For either tuple
\begin{equation}\label{two-tuples}
 (x,x,x+y,y),\qquad (x,x+y,x+\kappa y,y)
       \quad(\kappa\in k^\times\text{ a nonsquare}),
\end{equation}
the product is defined and has index \(p\). More precisely, if
\(E/F\) is finite and \(p\nmid[E:F]\), then
\[
 0\notin\res_{EL/E}\cV_E(\alpha_E).
\]
All \(p+1\) degree-\(p\) subextensions of \(L/F\) give a zero.
\end{thm}

The first edition of \cite{RB} treats \(E=F\). We include the needed
arguments so that no claim of that preprint is a hypothesis here.
Restriction--corestriction detects a fixed nonzero value. The index
problem also quantifies over systems that first appear over \(E\).
In \cite[Remark 4.1]{MS2} odd-degree descent is proved for fourfold
products modulo two. The present examples concern the ordinary
vanishing question of \cite[Conjecture 1.6]{MT} at odd primes.
The examples in \cite[Theorem 1.3]{MS} have no defining system.

\begin{thm}\label{two-geometry}
Suppose \(K=\mathbf C\). For either tuple \eqref{two-tuples}, the
Harpaz--Wittenberg splitting space \(V\) has index \(p\) and is
geometrically rational. For every extension \(E/F\) the natural map
\[
 \Br(E)\longrightarrow\Br_{\nr}(E(V)/E)
\]
is an isomorphism. For \(p=3\) there are points over the henselization at
every nontrivial valuation of \(\mathbf C(a,t_2)\) trivial on \(\mathbf C\),
in particular over every divisorial completion. These assertions on index,
geometric rationality, Brauer groups and local points hold also for
any smooth proper compactification.
\end{thm}

We prove the prime-to-\(p\) assertion on a smooth cover of projective
space. Its Picard group need not have rank one. Removing the coefficients
of the invariant prime divisors produces new line bundles \(U_i\).
The intersection identity will be tested on mixed powers. A final
intersection involving only the \(U_i\) and one orbit representative
is evaluated on normalizations of curves. This is the step that allows
arbitrary new systems on the cover.

\section{Producing defining systems}\label{two-defs}
Let \(U_j=U_j(k)\) be the upper unitriangular group. Set
\(\UU_5=U_5/(1+k E_{15})\). For continuous inhomogeneous cochains use
\(df(g,h)=f(h)-f(gh)+f(g)\) in degree one. A defining system with
first superdiagonal \(a_1,\dots,a_4\) is a continuous homomorphism
\(\GG_F\to\UU_5\) with that first superdiagonal. Indeed matrix multiplication
is equivalent to
\[
 dc_{ij}=-\sum_{i<h<j}c_{ih}\cup c_{hj}
 \quad(i<j,\ (i,j)\ne(1,5)),\qquad c_{i,i+1}=a_i.
\]
We take its value to be the class of \(\sum_{1<h<5}c_{1h}\cup c_{h5}\).
An overall sign has no effect here. Zero occurs among the values precisely
when \emph{some} homomorphism to \(U_5\) has the prescribed first entries.
This is the degree-one form of Dwyer's criterion \cite{Dwyer,MS}.

\begin{lem}\label{two-cyclic}
Suppose \(\mu_p\subset F\), \(\mathrm{char}(F)\ne p\) and
\(\alpha,\beta\in H^1(F)\) with \(\alpha\ne0\) and
\(\alpha\cup\beta=0\). There exist one-cochains \(f,h\) with
\[
 df=-\alpha\cup\beta,\qquad
 dh=-\alpha\cup f-\tbinom{\alpha}{2}\cup\beta.
\]
Here the binomial is evaluated pointwise.
\end{lem}
\begin{proof}
Let \(E\) be the extension cut out by \(\alpha\). By the cyclic algebra
norm criterion, \(\beta\) is a norm from \(E\) modulo \(p\)-th powers.
In Kummer cohomology this says that it is a corestriction. Under Shapiro's
isomorphism the augmentation of the regular permutation module
\(k[C_p]\), acted on through \(\alpha\), induces corestriction.
Consequently a continuous cocycle with values in \(k[C_p]\) has augmentation
\(\beta\) (degree-one coboundaries with trivial coefficients are zero).
Write \(k[C_p]=k[U]/(U^p)\), with a generator acting by \(1+U\).
The expansion of this cocycle modulo \(U^3\) is \(\beta+fU+hU^2\).
The cocycle rule with action \((1+U)^{\alpha(g)}\) gives both identities.
This also works for \(p=3\). Compare the augmentation method in \cite{LLSWW}.
\end{proof}

Let \(x,y\) be independent characters, and use the same letters for
the coordinates on \(Q=k^2\) via the quotient \(\pi=(x,y)\).
Write \(a_i\in Q^*\), with their inflations understood. Use the ordered
basis \(x,y\) for determinants. Define
\begin{align}
 D&=(\det(a_1,a_2),\det(a_2,a_3),\det(a_3,a_4)),\label{two-D}\\
 \theta_{(l,m,n)}&=(m a_1-l a_3,\ n a_2-m a_4)\in (Q^*)^2 .\label{two-theta}
\end{align}
The rank of a pair of forms is the dimension of their span.

\begin{prop}\label{two-defined}
If \(\mathrm{char}(F)\ne p\), \(\mu_{p^2}\subset F\) and \(x\cup y=0\),
then every four-tuple of forms in this plane admits a defining system.
\end{prop}
\begin{proof}
First write \(D=\sum_j v_j\) with \(\rank\theta_{v_j}\le1\).
Indeed \(e_1,e_3\) have this property. If \(D_2\ne0\), the forms \(a_2,a_3\)
are independent. Choose \(l\) so that \(a_1-l a_3\) is independent of \(a_2\).
There is a unique \(n\) for which \(n a_2-a_4\) is a multiple of
\(a_1-l a_3\). Thus \((l,1,n)\) completes a basis of the desired type.
Scalar factors can be absorbed into the vectors. If \(D_2=0\), use only
\(e_1,e_3\).

Choose \(\alpha_j,\beta_j\in Q^*\) with
\(\det(\alpha_j,\beta_j)=1\) such that both components of \(\theta_{v_j}\)
are multiples of \(\alpha_j\). By graded commutativity at odd \(p\), the
inflated cup \(\alpha_j\cup\beta_j\) vanishes. Take \(f_j,h_j\) as in
Lemma~\ref{two-cyclic}. For the second superdiagonal choose
\[
 C=(C_1,C_2,C_3)=\sum_j v_j f_j+\pi^* B,\qquad
 dC_i=-a_i\cup a_{i+1}
\]
with \(B\) a vector of one-cochains on \(Q\). Such a correction exists
because in \(H^2(Q,k)\) the product of two forms is their determinant
times \(x\cup y\). Hence the discrepancies of the differentials are
already coboundaries on \(Q\).

The third superdiagonal requires the two cocycles
\[
 R_i=a_i\cup C_{i+1}+C_i\cup a_{i+2},\qquad i=1,2,
\]
to be exact. Closedness follows from the equations for \(dC_i\).
Work momentarily modulo coboundaries and inflations of \emph{arbitrary}
two-cochains on \(Q\). For a form \(a\) and \(df=-\alpha\cup\beta\)
one has \(f\cup a\equiv-a\cup f\). In fact the pointwise product satisfies
\[
 d(fa)(g,h)=-f(g)a(h)-a(g)f(h)
             -\alpha(g)\beta(h)(a(g)+a(h)).
\]
It follows that \((R_1,R_2)\equiv\sum_j\theta_{v_j}\cup f_j\) componentwise.
Each summand is zero in this quotient by the second identity in
Lemma~\ref{two-cyclic}. Thus \(R_i=dB_i'+\pi^*\omega_i\), and
\(d\omega_i=0\) since \(\pi\) is surjective.

Finally \(H^2(Q,k)\) is spanned by \(x\cup y\) and the two Bocksteins
of \(x,y\), by the cyclic group calculation and K\"unneth. All three
inflate to zero. Indeed \(x,y\) lift to characters modulo \(p^2\) by
Kummer theory and the roots of unity hypothesis. This proves exactness
of both \(R_i\), with the same three middle cochains.
\end{proof}

\section{A projective model for the two characters}\label{two-model}
For now suppose \(K\) is algebraically closed of characteristic different
from \(p\). Let \(Z_i\), indexed by \(i\in\mathbf Z/p\), be homogeneous
coordinates on \(\PP=\PP^{p-1}_K\). On the polynomial ring set
\[
 A Z_i=Z_{i+1},\qquad B Z_i=\zeta^{-i}Z_i,\qquad C Z_i=\zeta Z_i .
\]
Then \(AB=CBA\). The group \(G\) they generate is \(U_3(k)\) via
\(A\mapsto 1+E_{12}\), \(B\mapsto 1+E_{23}\), \(C\mapsto 1+E_{13}\).
The elements \(B^v A^u C^w\) are distinct, with multiplication given by
\[
 (u,v,w)(u',v',w')=(u+u',v+v',w+w'+uv').
\]
On the degree-zero function field \(L=K(\PP)\) the action factors through
the faithful quotient \(Q=G/\cl C\), with coordinates \(x=u,y=v\).
Set \(F=L^Q\).

\begin{lem}\label{two-rational}
The fields \(L/F\) and the two characters just constructed agree with
those of Theorem~\ref{two-main}.
\end{lem}
\begin{proof}
Write \(u_i=Z_{i+1}/Z_i\), so \(\prod_i u_i=1\) and \(L=K(u_i:i\bmod p)\).
Then \(A\) shifts the \(u_i\) and \(B\) multiplies them by \(\zeta^{-1}\).
The field of the ratios \(u_i/u_0\) equals \(L^{\cl B}\), since it contains
\(u_0^p\) and \(B\) has order \(p\). Put
\[
 V_j=\sum_i\zeta^{-ij}u_i,\qquad
 r=V_1/V_0,\qquad t_j=V_j/(V_0r^j)\quad(2\le j<p).
\]
Fourier inversion shows that the field of ratios is
\(K(r,t_2,\ldots,t_{p-1})\). Its transcendence degree is \(p-1\), so these
generators are independent. As \(A V_j=\zeta^j V_j\), the invariants are
\(F=K(a,t_2,\ldots,t_{p-1})\) with \(a=r^p\). Now
\[
 u_i=\frac{V_0}{p}
 \left(1+\zeta^i r+\sum_{j=2}^{p-1} t_j(\zeta^i r)^j\right).
\]
Multiplying gives \(b=(p/V_0)^p\). The roots \(r,p/V_0\) have respective
characters \(x,y\), since \(B V_0=\zeta^{-1}V_0\). They generate \(L/F\).
\end{proof}

We need a specific primitive of \(-x\cup y\) on \(\GG_F\). Set
\[
 J=\sum_i Z_i^p,\qquad T=Z_0^p/J\in L^\times,\qquad \eta^p=T .
\]
The smooth hypersurface \(J=0\) is reduced and has no component \(Z_0=0\).
Thus \(T\) is not a \(p\)-th power. The action extends to \(L(\eta)\) by
\(g\eta=(g Z_0/Z_0)\eta\) for \(g\in G\). The formula respects the defining
equation since \(J\) is invariant, and respects multiplication by cancellation
of the ratios. The element \(C\) acts by \(\zeta\) on \(\eta\), so the action
is faithful. Comparing degrees gives \(\Gal(L(\eta)/F)=G\). Its top-right
entry \(\tau\) as a cochain on \(\GG_F\) satisfies
\begin{equation}\label{two-tau}
 d\tau=-x\cup y,\qquad \tau|_{\GG_L}=(T).
\end{equation}

\section{Covers and invariant intersections}\label{two-covers}
We work over algebraically closed \(K\) until the end of the index
argument. Put \(n=p-1\). On a smooth projective integral \(Q\)-variety
with a \(Q\)-equivariant generically finite morphism
\[
 \pi:X\longrightarrow\PP=\PP_K^n,\qquad
 h=\pi^*\Ocal_{\PP}(1),\qquad e=\int_X h^n,
\]
we use additive notation for line bundles. The integral of a product of
divisor classes means the degree of the resulting zero-cycle. The group
\(Q\) acts on \(\PP\) as in Section~\ref{two-model}. Every nonidentity element
has finitely many fixed points, since a lift is either diagonal with
distinct eigenvalues or a weighted cycle with separable characteristic
polynomial \(X^p-c\). There is no common fixed point by the scalar
commutator. In particular \(X\) has no \(Q\)-fixed point.

\begin{lem}\label{two-smooth}
Given \(E/F\) finite of degree prime to \(p\), one may further extend
\(E\) by a finite extension of degree prime to \(p\) so that \(EL\)
has a model \(X\) as above with \(p\nmid e\) and \(K(X)^Q=E\), using the
enlarged \(E\) in these formulas.
\end{lem}
\begin{proof}
The fields \(E,L\) are linearly disjoint since \(L/F\) is Galois of
\(p\)-power degree and \(p\nmid[E:F]\). The normalization \(X_0\) of
\(\PP\) in \(EL\) is projective and has its natural \(Q\)-action.
In characteristic zero, equivariant resolution of \(X_0\) suffices
\cite{Wlo}. No further extension is then needed.

Here are details for positive characteristic. Let \(Y=X_0/Q\), a
normal projective model of \(E\), and include the supports of the
zeros and poles of \(a,b\) in a proper closed subset of \(Y\).
Apply \cite[Thm.~3.5(ii),(iii)]{ITX} to \(Y\) over the perfect field
\(K\), with auxiliary prime \(p\) invertible in \(K\). The base is
universally \(p'\)-resolvable (it is a field). Take an integral regular
projective alteration of degree prime to \(p\) with the inverse image
of that subset a simple normal crossings divisor. Use its function
field \(E'\). The normalization in \(E'L\) of this alteration maps
equivariantly to \(X_0\) by normality and integrality over \(Y\).

With its reduced inverse boundary this normalization is log regular.
Indeed, \'etale locally on the regular base the two radicands are units
times Laurent monomials in boundary parameters. Extract the \(p\)-th
roots of the units by an \'etale base change. In the boundary lattice
\(\Z^s\) adjoin the two exponent vectors divided by \(p\). On each
local branch the normalized monoid is the intersection of this enlarged
lattice with the nonnegative orthant. This follows by saturation of the
monomial algebra, or by taking invariants of the coordinatewise root
cover under the subgroup fixing both monomials. The remaining parameters
are smooth factors. Thus the charts are toric with their toric boundaries.
Apply the functorial resolution of log regular schemes
\cite[Thm.~3.4.9]{ITVIII}. The action preserves the boundary and acts
by strict automorphisms, so lifts functorially. The normalized blowups
are projective, and the new \(e=[E':F]\) is prime to \(p\).
\end{proof}

\begin{lem}\label{two-test}
Suppose \(Z\) is a \(Q\)-invariant integral cycle on \(X\) of dimension
\(r<n\), where integral refers to the coefficients. Its degree against
any product of \(r\) factors, each \(h\) or the class of a \(Q\)-invariant
Cartier divisor, is divisible by \(p\). Moreover every top product on \(X\)
of these types of factors involving at least one invariant Cartier divisor
is divisible by \(p\).
\end{lem}
\begin{proof}
First a \(Q\)-stable integral subvariety of \(\PP\) of dimension \(d<n\)
has degree divisible by \(p\). Its homogeneous coordinate ring in degree
\(m\) carries the Heisenberg action with scalar \(\zeta^m\). If \(p\nmid m\),
\(B\) permutes the \(p\) eigenspaces of \(A\) cyclically, so the dimension
is divisible by \(p\). Multiply the Hilbert polynomial by \(d!\) to
obtain an integer polynomial, using the shifted binomial basis. It has
degree at most \(p-2\) and vanishes modulo \(p\) on every nonzero residue.
Its leading coefficient is the degree of the subvariety, proving the claim.
The same divisibility holds for an invariant cycle of dimension \(<n\),
by grouping its components into orbits.

For an invariant cycle on \(X\), cutting by a \(Q\)-linearized line
bundle gives a class represented by an invariant integral cycle. In fact
choose an integral component \(W\) of each orbit and let \(S\) stabilize it.
The kernel of the \(S\)-action on \(K(W)\) acts on the generic fibre by
a character with values in \(\mu_p(K)\). Extend this character to \(S\)
and twist by its inverse. Hilbert 90 for the faithful quotient supplies
a nonzero invariant rational section for the twisted action. Its divisor
on \(W\) is \(S\)-invariant, and twisting did not change the underlying
bundle. Translate this cycle over the orbit and use additivity.
Every invariant Cartier divisor has a natural linearization.
Cut by these factors first, then push to \(\PP\) by \(\pi\) and use
the projection formula for the remaining powers of \(h\). The pushed
cycle has dimension \(<n\) in both cases.
\end{proof}

\section{Divisors of a system on a cover}\label{two-coverdata}
Take \(K(X)=EL\) as in Lemma~\ref{two-smooth} and an arbitrary system
over \(E\) for a tuple in \eqref{two-tuples}. On \(\GG_{EL}\) the second
and third superdiagonals are vectors of characters \(w=(w_1,w_2,w_3)\)
and \(z=(z_1,z_2)\), since the first entries vanish there. With \(D\)
and \(\theta\) as in \eqref{two-D}--\eqref{two-theta} we have
\begin{equation}\label{two-restriction}
 w_i=D_i(T)+\res(f_i),\qquad (q^{-1}-1)z=\theta_w(q)
\end{equation}
for \(f_i\in E^\times\), with parentheses denoting Kummer classes.
Indeed \(c_{i,i+2}-D_i\tau\) has differential inflated from a coboundary
on \(Q\). Subtracting a normalized primitive on \(Q\) gives a character.
The second equality follows by conjugating the matrix of an element of
\(\GG_{EL}\) by a lift of \(q\), using \(qz(s)=z(g^{-1}sg)\).
Conjugation also leaves \(w\) invariant. The value restricts to
\(w_1\cup w_3\), the only surviving term.

For every prime divisor \(P\) on \(X\), write \(d_P=v_P(w)\in k^3\) for
the vector of orders modulo \(p\). It is constant on the orbit and
\begin{equation}\label{two-support3}
 \theta_{d_P}|_{\stab_Q(P)}=0
\end{equation}
by taking valuations in \eqref{two-restriction}. In the two cases the data are
\begin{align}
 D&=(0,1,1),&
 \theta_{(l,m,r)}&=((m-l)x-ly,\ rx-my),\label{two-aform}\\
 D&=(1,\kappa-1,1),&
 \theta_{(l,m,r)}&=((m-l)x-\kappa ly,\ rx+(r-m)y).\label{two-bform}
\end{align}
In particular \(\theta\) is injective, and \(d_P=0\) for every
\(Q\)-stable prime.

Choose integral lifts of \(D_i\) and write \(J_X=\pi^*[J=0]\). Define
\[
 A_i=\dv_X(f_i)-D_iJ_X,\qquad
 U_i=\sum_{\stab_Q(P)=Q}\frac{\operatorname{ord}_P A_i}{p}P,\qquad
 R_i=A_i-pU_i.
\]
These divisors are integral and \(Q\)-invariant. Write \(L_i=D_i h+U_i\)
in \(\Pic(X)^Q\). We use invariance of the class \(h\), without
assuming that a hyperplane representative is invariant. The orders
of \(A_i\) reduce to those of \(w_i\), as the numerator of \(T\)
contributes a multiple of \(p\). Thus the \(R_i\) have coefficient
exactly zero on all stable primes and \(R_i\sim-p L_i\).
The divisor of the specific representative \(T^{D_i}f_i\) is
\(R_i+p(D_i\pi^*[Z_0=0]+U_i)\).

For each line \(H\le Q\), let \(C_{i,H}\) be the divisor obtained by
taking one representative of each orbit with stabilizer \(H\), using
its coefficient in \(R_i\). Use the same representatives for all \(i\).
Write \(N_B\) for the sum of translates by a subgroup \(B\). For a
complementary line \(B\) to \(H\) we have, for an integral divisor \(D'\)
depending on \(i,H\),
\begin{equation}\label{two-norm}
 N_B C_{i,H}=R_i-N_H D'.
\end{equation}
Indeed every remaining orbit is free under \(H\).
Taking degrees against \(h^{n-1}\), grouping by the full \(Q\)-orbits
and dividing the integer equality by \(p\) gives
\begin{equation}\label{two-sum}
 \sum_H\int_X C_{i,H}h^{n-1}\equiv-\int_X L_i h^{n-1}
                         \equiv-eD_i\pmod p.
\end{equation}
The free orbits have size \(p^2\), and the last congruence uses
Lemma~\ref{two-test}.

\section{Two intersection lemmas}\label{two-keysection}
The following congruence uses the assumption on the value of the system.
The subsequent lemma on curves uses only the shape of its divisors.

\begin{lem}\label{two-gamma}
If \(w_1\cup w_3=0\), then for each \(H\) and every product \(Z\) of
\(n-2\) classes from \(h,U_1,U_3\), including the empty product,
\begin{equation}\label{two-gamcon}
 \int_X(C_{1,H}L_3-C_{3,H}L_1) Z\equiv0\pmod p .
\end{equation}
\end{lem}
\begin{proof}
Let \(r_P,s_P\) be the integer coefficients of \(R_1,R_3\). Form
the actual codimension-two cycles
\[
 \Gamma_P=\frac1p\sum_{P'\ne P}
   (s_P r_{P'}-r_P s_{P'})[P]\cdot[P'] .
\]
The intersections are proper. To see that every coefficient is integral,
work at a codimension-two point on \(P\). Divide the two representatives
in Section~\ref{two-coverdata} by the \(p\)-th powers of local equations for
the corresponding correction divisors, obtaining local rational functions
\(f,g\) with divisors \(R_1,R_3\). Their classes have zero cup, so the
tame symbol gives
\(
 (f^{s_P}/g^{r_P})|_P\in K(P)^{\times p}
\)
up to an irrelevant sign. In the regular local ring the factor defining
\(P\) cancels exactly. Push the divisor on the normalization of \(P\)
down to \(P\). Its coefficient at the chosen point equals the numerator
of the displayed intersection coefficient. Indeed in a one-dimensional
local domain the length modulo a nonzero local equation is the sum
of its orders on the normalized branches weighted by residue degrees.
This follows from the normalization exact sequence because the cokernel
has finite length and multiplication on it has kernel and cokernel of
equal length. Thus integrality holds even for singular \(P\).

The \(\Gamma_P\) are equivariant, their sum is the zero cycle as a
formal sum, and in the Chow group their degrees satisfy
\[
 \int_X\Gamma_P Z=\int_X[P](r_P L_3-s_P L_1)Z.
\]
In fact multiplication by \(p\) on both sides gives the same integer
by \(R_i\sim-pL_i\), with the self-intersection terms cancelling.
Sum over the representatives for \(H\). A component \(W\) of codimension
two with stabilizer not containing \(H\) contributes in a free \(H\)-orbit
inside each summand. A \(Q\)-stable \(W\) contributes zero modulo \(p\)
by Lemma~\ref{two-test}.

If \(\stab_Q(W)=H\), write \([W]\Gamma\) for its coefficient and
\(\mathcal P_H\) for the chosen representatives. The total multiplicity
for the orbit of \(W\), whose members have equal degree against \(Z\), is
\[
 \sum_{P\in\mathcal P_H}\sum_{q\in Q/H}[qW]\Gamma_P
 =\sum_{\stab_Q(P)=H}[W]\Gamma_P
 =-\sum_{\stab_Q(P)\ne H}[W]\Gamma_P .
\]
Here the first equality moves \(q^{-1}\) onto \(P\). In the last
sum stable primes have \(\Gamma_P=0\), and the other primes occur in
free \(H\)-orbits with constant coefficient at \(W\). This proves
\eqref{two-gamcon}.
\end{proof}

\begin{lem}\label{two-lastmoment}
For every \(i,H\) and every \(Q\)-invariant integral Cartier divisor \(U\),
\[
 \int_X C_{i,H} U^{n-1}\equiv0\pmod p.
\]
\end{lem}
\begin{proof}
Write \(C=C_{i,H}\), with its natural \(H\)-linearization. By the cutting
argument of Lemma~\ref{two-test}, \(U^{n-1}\) has a representative which
is a \(Q\)-invariant curve cycle. Consider each orbit of integral
curves separately. If its stabilizer does not contain \(H\), the
intersection degrees with \(C\) are constant in free \(H\)-orbits.
If its stabilizer is \(H\), sum over the orbit of a curve \(Y\) to
obtain
\[
 (N_B C)\cdot Y=R_i\cdot Y-(N_H D')\cdot Y\equiv0\pmod p.
\]
Use \eqref{two-norm}, the divisibility of the class of \(R_i\) by \(p\),
and \(H\)-invariance of \(Y\).

Now let \(Y\) be \(Q\)-stable and let \(\widetilde Y\) be its normalization.
The action of \(H\) on this smooth curve is faithful. Otherwise its
image in \(\PP\) would be contained in the finite \(H\)-fixed locus,
hence would be a single \(Q\)-fixed point. Choose a generator of \(H\).
At a fixed point \(P\) of \(\widetilde Y\) write \(a_P\in k^\times\)
for its weight on a local parameter modulo its square, and \(b_P\)
for its weight on the fibre of the restriction of \(\Ocal_X(C)\),
using the same action on functions and sections. The first weight is
nonzero: averaging would otherwise give an invariant uniformizer and
a trivial action on the completed local ring. Hilbert 90 gives an invariant
rational section. At a fixed point its order \(j\) satisfies
\(ja_P+b_P=0\) in \(k\), by the leading term. All other points occur
in free \(H\)-orbits. Thus
\[
 C\cdot Y\equiv-\sum_{P\in\widetilde Y^H} b_P/a_P\pmod p.
\]

The complement \(B\) acts freely on this fixed set, since \(X\)
has no \(Q\)-fixed point. The \(a_P\) are constant on each \(B\)-orbit.
The sum of the \(b_P\) along such an orbit is the fibre weight of
\(\Ocal_X(N_B C)\) at one point, pulled back to the curve. It is zero
by \eqref{two-norm}, as we check with the natural divisor linearizations.
The principal divisor of the invariant function \(f_i\) has weight zero.
The bundle of \(J_X\) is the pullback of \(\Ocal(p)\) with its
\(H\)-linearization from an order-\(p\) lift of the generator. Indeed
the section \(J\) is fixed by that lift. Its fibre weight at an
\(H\)-fixed point is \(p\) times a character, hence zero. The term
\(pU_i\) also has weight zero. Finally the bundle of \(N_H D'\) is
the tensor product of the translates of \(\Ocal_X(D')\). At a fixed
point the cyclic permutation of these one-dimensional factors has
trivial action on their tensor product, as the composite around the
cycle is the identity. This proves the required cancellation on
\(\widetilde Y\).
\end{proof}

\section{Eliminating the extra divisor classes}
\begin{proof}[Proof of Theorem~\ref{two-main}]
Independence of \(x,y\) follows over algebraically closed constants by
Section~\ref{two-model}, hence over \(K\). Their cup is zero by the norm
equation, so Proposition~\ref{two-defined} supplies a defining system.
If a value over \(E\) restricts to zero over \(EL\), this persists
under further base change. In passing to algebraically closed constants
choose a field factor of degree prime to \(p\) over the enlarged base:
in the finite tensor algebra the degree is the sum of residue degrees
weighted by lengths. Thus it suffices to work with the smooth model
of Lemma~\ref{two-smooth}. We would have \(w_1\cup w_3=0\) on this model.

For each line \(H\) in \(Q\), evaluation of \(\theta\) on a generator
has rank two in both \eqref{two-aform} and \eqref{two-bform}. Indeed each of
the two rows is nonzero. Dependence would force the coefficients of
\(l\) and \(r\) to vanish simultaneously, impossible since the middle
two forms of each tuple are independent. Choose a generator \((l,m,r)\)
of this one-dimensional kernel. By \eqref{two-support3} there is an
integral divisor \(C\) such that coefficientwise
\[
 (C_{1,H},C_{2,H},C_{3,H})\equiv(l,m,r)C\pmod p .
\]
Explicitly, for any nonzero coordinate \(b_j\) of \((l,m,r)\),
take \(C\) to be \(C_{j,H}\) times an integer lifting \(b_j^{-1}\).
Lemma~\ref{two-lastmoment} therefore applies to \(C\).
If \(\delta=lD_3-rD_1\ne0\) in \(k\), choose an invariant integral
divisor \(U\) lifting \((lU_3-rU_1)/\delta\) modulo \(p\) by taking
integer lifts of the two scalars. Lemma~\ref{two-gamma} now reads
\[
 \int_X C(h+U)Z\equiv0\pmod p
\]
for every allowed test product and hence its linear combinations.
Since \(h^{n-1}-(-U)^{n-1}\) is divisible by \(h+U\), Lemma~\ref{two-lastmoment}
implies
\[
 \int_X C h^{n-1}\equiv\int_X C(-U)^{n-1}\equiv0\pmod p.
\]
Consequently such a line contributes nothing in \eqref{two-sum}.

In \eqref{two-aform} an exceptional line would require \(l=0\).
The two forms \(mx,rx-my\) then have determinant \(-m^2\), so
\(m=0\). All lines therefore contribute zero in the second coordinate,
contrary to \(-eD_2=-e\). In \eqref{two-bform} an exceptional line requires
\(l=r\). The determinant condition becomes
\((m-l)^2=\kappa l^2\), impossible for a nonzero vector. This contradicts
\eqref{two-sum} in the first coordinate.

Over any degree-\(p\) intermediate field of \(L/F\) the entries are
multiples of a single character. Lift that character modulo \(p^2\)
using \(\mu_{p^2}\), and send \(1\) to the unitriangular matrix with
the prescribed four multipliers as its first superdiagonal and zeros
further up. Its order divides \(p^2\) since \(p^2\ge5\).
This gives a zero and finishes the index calculation.
\end{proof}

\section{The splitting space and its Brauer group}
In this section \(K=\mathbf C\). Let \(U=U_5(k)\), let \(A=k^4\)
be its first superdiagonal quotient, and let \(M\) be the kernel.
Put \(Z=1+k E_{15}\). For \(N=|U|+1\) embed \(U\) in \(\SL_N\) by
the augmented regular representation. Let \(T_\alpha\) be the
\(A\)-torsor of one of the tuples \eqref{two-tuples}. We use
\cite[(2.2), Prop.~2.5]{HW}:
\[
 V=(\SL_N\times T_\alpha)/U,\qquad
 V(E)\ne\varnothing\quad\Longleftrightarrow\quad
 0\in\cV_E(\alpha_E).
\]
The action is the right diagonal action. Indeed a point gives a
\(U\)-torsor lifting \(T_\alpha\), and conversely the associated
\(\SL_N\)-torsor is trivial by Hilbert 90. Thus \(V\) is a homogeneous
space with geometric stabilizer \(M\simeq U_3(k)\times k^3\), the
Heisenberg factor using positions \(13,35,15\). In particular
\([M,M]=Z\). The index of \(V\) is the index of the tuple.

\begin{lem}\label{two-brinject}
For any extension \(E/F\) the map \(\Br(E)\to\Br(V_E)\) is injective.
\end{lem}
\begin{proof}
The geometric units on \(V\) are constant by pullback to \(\SL_N\).
We have \(\Pic(\overline V)=\operatorname{Hom}(M/Z,\mu_p)\)
by the character description of line bundles on the quotient
\cite[Section 3]{HW}. We show that every invariant character descends
to a line bundle. Choose a defining system, viewed as a homomorphism
\(\bar\rho:\GG_E\to U/Z\). In geometric coordinates the descent on
\(\SL_N/M\) is \(sM\mapsto \sigma(s)u_\sigma^{-1}M\), where
\(u_\sigma\) is any lift of \(\bar\rho(\sigma)\). The same formula
on \(\SL_N/Z\) is genuine descent, since the discrepancy in multiplication
lies in \(Z\). It is compatible with the right action of \(M/Z\) with
Galois action by conjugation by \(u_\sigma\). Pushing this torsor out
by any invariant character yields the line bundle in question, up to
the usual choice of sign for associated bundles. The low-degree
Hochschild--Serre sequence gives injectivity.
\end{proof}

\begin{prop}\label{two-unram}
For every field extension \(E/F\),
\(\Br_{\nr}(E(V)/E)=\Br_0(V_E)\), the image of \(\Br(E)\).
\end{prop}
\begin{proof}
We give details because the number-field assumption in
\cite[Cor.~6.2]{HW} would not apply here. The geometric unramified
Brauer group vanishes by \cite[Prop.~4.1]{HW}. Set
\(D'= \operatorname{im}(\alpha_E)\subseteq Q\), identifying the plane
with its image in \(A\), and write
\(B=M/Z=W\oplus Z'\), where \(W=k^3\) and \(Z'=k^2\) are the second
and third superdiagonals. The action is
\[
 q(w,z)=(w,z+\theta_w(q)).
\]
We claim that any unramified class modulo constants maps injectively
into \(H^1(D',B^*)\) with a representative \(f\) satisfying
\begin{equation}\label{two-orth}
 f(q)|_{B^q}=0\quad (q\in D').
\end{equation}
Indeed the roots of unity lie in \(E\), so the cyclotomic action is
trivial. The outer action factors through \(D'\). The exact sequence
\cite[(3.1)]{HW} and \cite[Cor.~3.5]{HW} put the class in the indicated
group by inflation and give orthogonality to the images of the invariant
conjugacy classes in \(M\). These span all of \(B^q\) by
\cite[Prop.~6.1]{HW} in length four. On the infinite cyclic group
the pairing is evaluation of the cocycle on the generator against a
fixed vector. This gives \eqref{two-orth}. Only necessity is used, with
no assumption on \(H^3(E,\mathbf G_m)\).

For cyclic \(D'\) the assertion follows because the annihilator of
\(B^q\) is \((q-1)B^*\) for a generator. Suppose \(D'=Q\). Since \(Z'\)
is pointwise fixed, \(f\) takes values in \(W^*\), a trivial module,
so its coordinates \(f=(f_1,f_2,f_3)\) are linear forms on \(Q\).
Writing \(q\) in the original four coordinates as \((a,b,c,d)\),
condition \eqref{two-orth} says
\[
 f(q)\in\operatorname{span}\{(-c,a,0),(0,-d,b)\}.
\]
Thus \(f_1\) is a constant multiple of \(c\) and \(f_3\) a constant
multiple of \(b\), by restricting to the respective kernels.
Subtract a fixed linear combination of the two displayed rows,
which is a coboundary from \((Z')^*\) up to sign. The remaining
middle coordinate vanishes wherever \(bc\ne0\). Since \(b,c\)
are independent and \(p>2\), these points span the plane. The cocycle
is a coboundary, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two-geometry}]
Theorem~\ref{two-main}, Lemma~\ref{two-brinject} and Proposition~\ref{two-unram}
give the index and Brauer assertions. For geometric rationality work
over an algebraic closure. The Heisenberg representation on the
\(p\) coordinates of Section~\ref{two-model} has rational invariant field:
taking invariants by the scalar centre first gives \(K(\PP)(J)\)
with the constants enlarged, and then the quotient field is rational
by the ratio calculation. Adjoin three independent coordinates on
which the three extra cyclic factors act separately by scalar characters.
The resulting faithful representation \(W_0\) of \(M\) has rational
invariant field and is generically free.

Under right multiplication the first \(N-1\) rows of a matrix form a
representation containing \(W_0\) as a summand, since the regular
representation of \(U\) restricts to copies of the regular representation
of \(M\). The remaining summand over the generic \(M\)-orbit of \(W_0\)
descends as a vector space, hence contributes only independent variables.
Over the generic first \(N-1\) rows, the last row with determinant one
is an affine hyperplane defined by a nonzero linear functional. The
functional descends together with the ambient last row by invariance of
determinant. Thus this last quotient also contributes only independent
variables. This proves rationality over the algebraic closure.

For local solubility, let \(v\) be a nontrivial valuation of \(F\)
trivial on \(\mathbf C\). Work in its henselization \(D\) with value
group \(\Gamma\). First, for any of our odd primes, suppose some
character \(\chi=(u)\) in the span of \(x,y\) has \(v(u)\notin p\Gamma\).
Then every \((s)\) in the span is proportional to \(\chi\) over \(D\).
Indeed \(\chi\cup(s)=0\), so \(s\) is the norm of
\(z=\sum_{j=0}^{p-1}d_j\lambda^j\), where \(\lambda^p=u\).
The nonzero terms have distinct values modulo \(\Gamma\). Divide by
the unique term of least value \(d_i\lambda^i\). The quotient and all
its conjugates have residue one by henselianity. Therefore
\(s/(d_i^p u^i)\) is a principal unit, hence a \(p\)-th power by
Hensel's lemma. The cyclic construction at the end of
Theorem~\ref{two-main} now gives a point.

Otherwise both characters are represented by units. When \(p=3\)
the residue field has transcendence degree at most one over \(\mathbf C\):
lifts of algebraically independent residues together with an element
of finite positive value are algebraically independent. Its Brauer group
is zero by Tsen's theorem and passage to the directed union of finitely
generated subfields. Thus \(H^2(-,k)\) over this residue field vanishes.
Lift the residue characters to the required \(U\)-homomorphism by
solving the successive entry equations there, and inflate to \(D\).
Divisorial completions are henselian and contain the corresponding
henselizations. This proves the local assertion.

Finally the index is unchanged upon smooth proper compactification by
the moving lemma for zero-cycles on a smooth variety. The unramified
Brauer group depends only on the function field over the ground field,
and the other two properties pass immediately to the compactification.
\end{proof}

\section{\texorpdfstring{Pro-\(p\)}{Pro-p} fields and independent tuples}
\begin{cor}\label{two-pspecial}
Let \(P\) be a Sylow pro-\(p\) subgroup of \(\GG_F\) in
Theorem~\ref{two-main}, and \(F^\dagger=(F^{\rm sep})^P\). The two
products over \(F^\dagger\) are defined, and all their values stay
nonzero on the common kernel. Their index is \(p\).
For \(K=\mathbf C\) one has \(\operatorname{cd}_p P=p-1\).
\end{cor}
\begin{proof}
A continuous map from \(P\) to a finite group that is a homomorphism
factors through \(P/(P\cap N)\) for some open normal \(N\) of \(\GG_F\),
and extends to \(PN\) by the quotient. Choose \(N\subseteq \GG_L\).
For a defining system on \(P\) this preserves its first entries. If
the restricted value were zero, the same assertion would hold after
shrinking \(N\): the pair of restricted characters \(w_1,w_3\) on
\(P\cap\GG_L\) would lift to \(U_3\). Factor this additional map through
the same finite quotient, shrinking \(N\) as necessary, and use
\(PN\cap\GG_L=(P\cap\GG_L)N\).
The open subgroup \(PN\) has prime-to-\(p\) index, contradicting
Theorem~\ref{two-main}. The quotient \(P\to Q\) is surjective, so the
degree-\(p\) construction still applies. For complex constants the
cohomological dimension assertion follows from the usual transcendence
degree bound and the nonzero top symbol of the \(p-1\) variables,
detected by successive residues. This symbol survives on \(P\) by
restriction--corestriction over finite subextensions and passage to
the limit.
\end{proof}

\begin{cor}\label{two-independent}
Let \(S\) be the complex rational function field of the regular
representation of \(\Delta=\UU_5\), and \(B=S^\Delta\). The four
independent first entries of its generic torsor have index \(p\).
\end{cor}
\begin{proof}
The quotient to \(\Delta\) gives a system. The four characters are
independent by surjectivity to \(k^4\). Killing the first character
in degree \(p\) gives a zero: retain the lower right four-by-four
block of the system and adjoin a trivial first row and column.

Suppose there is a lift of the tuple over a finite extension of \(B\)
of prime-to-\(p\) degree \(m\). Choose any system \(\rho\) in
Theorem~\ref{two-main} with complex constants. Let \(E/F\) be the finite
Galois extension with group \(I=\operatorname{im}\rho\). On \(E(V_0)\)
for the regular representation \(V_0\) of \(\Delta\), act diagonally by
\(I\) on the coefficients and the variables. Semilinear descent of
the linear forms gives
\[
 B\subseteq E(V_0)^I=F(z_1,\ldots,z_d),\qquad E(V_0)=E(z_1,\ldots,z_d).
\]
The pulled-back four characters coincide with those of \(\rho\):
the action on \(S\) is exactly the inclusion \(I\subseteq\Delta\).
The extension of degree \(m\) pulls back to a finite \'etale algebra
of degree \(m\), with a \(U_5\)-torsor and identification of the induced
first-entry torsor. Spread out these data on a nonempty open of
\(\mathbf A_F^d\), shrinking to preserve finite \'etaleness, ranks
and torsor isomorphisms. At an \(F\)-point of this open one of the
specialized fields has degree prime to \(p\), and gives a lift of
the tuple of Theorem~\ref{two-main}, a contradiction.
\end{proof}

\section{Parameters for a defined tuple}
We record a dimension statement to distinguish varying the field by
a prime-to-\(p\) extension from reducing the number of parameters.
Work over \(\mathbf C\). For either tuple in Theorem~\ref{two-main} minimize
\(\operatorname{trdeg}_{\mathbf C} E_0\) over finite prime-to-\(p\)
extensions \(E/F\) and subfields \(\mathbf C\subseteq E_0\subseteq E\)
over which the four characters descend \emph{as a defined tuple}.
This is essential dimension at \(p\) for this object of the functor
of defined tuples. The defining system itself need not descend.

\begin{prop}\label{two-ed}
This minimum is \(p-1\). The same lower bound holds if one only requires
that adjacent cups vanish over \(E_0\).
\end{prop}
\begin{proof}
Put \(n=p-1\). The upper bound is the presentation over \(F\).
In the first case the second and third descended entries, say \(b_0,c_0\),
give \(x_0=b_0,\ y_0=c_0-b_0\). In the second case use the first two
in the same way. They restrict to \(x,y\), and \(x_0\cup y_0=0\).
They are independent. Thus their \(Q\)-extension \(L_0/E_0\) admits
a lift to \(G=U_3(k)\) by solving the single top entry equation.
We have \(EL=EL_0\) with these \(Q\)-actions.

Take the Heisenberg representation on linear forms from
Section~\ref{two-model}. There is a nonzero equivariant linear map from
this representation to \(E_0^{\rm sep}\), with equivariance for the
absolute Galois group via the lift: this follows by semilinear descent
of the dual representation. Evaluating the coordinates at this map
gives projective ratios in \(L_0\), since the kernel of the \(Q\)-quotient
acts by scalars. Thus the normalization of \(\PP\) in \(EL\) admits a
\(Q\)-equivariant rational map to a second copy of \(\PP\) whose image
has dimension at most \(\operatorname{trdeg}_{\mathbf C} E_0\).
Let \(Y\) be the closed graph, with pullbacks \(M,N\) of the two
hyperplane bundles. The central scalar on these two linearizations is
the same. In particular for all integers \(u,v\) with \(p\nmid u+v\),
\[
 p\mid \chi(Y,M^u\otimes N^v)
\]
by the same eigenspace argument as in Lemma~\ref{two-test}, applied to
each cohomology group. One can use a smooth equivariant resolution
of the graph throughout without changing the two top degrees.

The Euler characteristic is a polynomial of total degree at most \(n\)
with top part \(\int_Y(uh_M+vh_N)^n/n!\), where \(h_M,h_N\) denote first
Chern classes. Multiplication by \(n!\) gives integer coefficients by
finite differences. In variables \(s=u+v,v\), its reduction vanishes
identically in \(v\) for each \(s\in k^\times\), because \(n<p\).
It is therefore a constant multiple of \(s^{p-1}-1\).
Comparing pure top coefficients yields
\[
 \int_Y h_M^n\equiv \int_Y h_N^n\pmod p .
\]
The left side is \([E:F]\), while a lower-dimensional image would make
the right side zero. This proves the assertion.
\end{proof}

\section{An additional conditional consequence}
The assertions above do not use the elementary type conjecture.
Here is a separate consequence conditional on the finitely generated
case asserted in \cite[Thm.~1.3]{Pst}. Let \(P\) be as in
Corollary~\ref{two-pspecial} for complex constants. Let
\(\widehat{P_{\mathrm{abs}}}\) denote the profinite completion of its
underlying abstract group. Strong vanishing in length \(m\) means that
vanishing of adjacent cups suffices for a lift to \(U_{m+1}\).

\begin{prop}[Conditional]\label{two-completion}
Assume the elementary type assertion of \cite[Thm.~1.3]{Pst} for the
finitely generated closed subgroups of \(P\). Every closed subgroup of
\(\widehat{P_{\mathrm{abs}}}\) then has strong vanishing in all lengths
\(m\ge3\) modulo \(p\), whereas \(P\) fails ordinary vanishing in length
four. In particular the four characters on \(P\) admit an abstract lift
to \(U_5\) but no continuous one.
\end{prop}
\begin{proof}
A topologically finitely generated closed subgroup \(H\) of \(P\)
is itself the absolute Galois group of the corresponding fixed field,
hence also its maximal pro-\(p\) quotient. This field contains all
roots of unity. By the stated assumption and
\cite[Thm.~1.2]{Quad} it has strong vanishing at the odd prime \(p\).

We spell out the compactness step, related to \cite[Thm.~12]{BO}.
Let \(U'\) be an abstract finite-index subgroup of \(P\) and suppose
a tuple of abstract characters on \(U'\) has chosen adjacent lifts
to \(U_3\). For a finite subset \(S\subset U'\), let \(H\) be the closed
subgroup of \(P\) generated by \(S\). By strong completeness \cite{NS},
\(H\cap U'\) is open in \(H\) and hence closed. It contains \(S\), so
\(H\subset U'\). The given characters and pair lifts restrict to
continuous maps on \(H\), again by strong completeness. A full lift
therefore exists on \(H\). Every finite collection of multiplication
and first-entry constraints in the compact space \(U_{m+1}^{U'}\)
is solvable by taking \(S\) to contain all the elements involved.
This gives an abstract lift on \(U'\).

Any open subgroup of the completion is the completion of its intersection
with \(P_{\rm abs}\), since a finite-index subgroup has the induced full
profinite topology. Thus the assertion holds there by the universal
property. For a closed subgroup, all given pair lifts and characters
factor through the same finite quotient induced by an open normal
subgroup of the ambient completion. They extend simultaneously to the
product of the closed subgroup with that open normal subgroup. Restrict
a lift back. The failure for \(P\) follows from Corollary~\ref{two-pspecial}.
\end{proof}

\par\medskip\noindent AI tools used: ChatGPT.
\end{document}